\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.0cm,textheight=25.0cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp Euclidean regularity thresholds for intrinsically regular Carnot surfaces},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Carnot groups, intrinsic regularity, central traces, Euclidean tangents}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Euclidean regularity of Carnot surfaces]{Sharp Euclidean regularity thresholds for intrinsically regular Carnot surfaces}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{abstract}
We prove that for any Carnot group of step $s\ge2$, any admissible positive codimension, and any integer $k\ge1$, all intrinsically $(m,\alpha)$-regular surfaces of that codimension are Euclidean $C^k$ submanifolds if and only if $m\ge ks$. At the critical class $(s-1,1)$ every such surface is locally a Euclidean Lipschitz graph, and its Euclidean blow-up limits are determined by its top-layer trace. Any nonempty compact connected family of top-layer slope matrices can be realized as exactly the family of planar Euclidean blow-up limits at a point with a unique homogeneous tangent subgroup.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
The intrinsic implicit function theorem \cite{FSSC} underlies regular hypersurfaces in Carnot geometry, where layer weights distinguish intrinsic from Euclidean differentiation. Idu--Maiale \cite[Section 5.4]{IM} prove Euclidean $C^1$ regularity at intrinsic order $m\ge s$ and ask about necessity. Magnani--Mirmina \cite{MM} exhibit greater-than-topological Euclidean dimension for $C_H^{1,\alpha}$ hypersurfaces ($\alpha<1$) and sharp dimension bounds and the $C_H^{1,1}$ Lipschitz endpoint in step two. We obtain the universal $C^k$ threshold $m\ge ks$ and the critical blow-up freedom in all admissible codimensions.

Let $G$ be a fixed Carnot group of step $s\ge2$ with stratified Lie algebra
$V_1\oplus\cdots\oplus V_s$ and total dimension $N$. Use first-kind exponential coordinates $(u,z)$, where $u=(u_1,\ldots,u_{s-1})$ and $z\in V_s$. The group dilations multiply each layer $V_i$ by $t^i$. Equip the layers with fixed Euclidean norms, and $G$ with a fixed homogeneous distance $d_G$. Choose a basis adapted to the layers with associated left-invariant vector fields $X_1,\ldots,X_N$, assigning a field its layer weight. We use precisely the intrinsic regularity class $C_G^{m,\alpha}(\Omega)$ of \cite[Definition 2.12]{IM}: the ordered left-invariant derivatives of weight at most $m$ exist and are continuous; for $\alpha>0$ those of weight exactly $m$ are locally $\alpha$-Hölder in $d_G$. When $m=0$, the definition applies to the function itself. We write $C^{l,1}$ for a Euclidean $C^l$ function whose $l$-th derivatives are locally Lipschitz, and do not require one additional continuous derivative.

An intrinsically $(m,\alpha)$-regular surface of codimension $c$ is as in \cite[Definition 3.1]{IM}, namely locally the zero set of $F\in[C_G^{m,\alpha}]^c$, with its Pansu horizontal differential surjective and its kernel complemented by a homogeneous subgroup at every point of the defining neighborhood. A positive codimension $c$ is admissible when $V_1$ contains a $c$-dimensional abelian subspace $H$ (that is, $[H,H]=0$). This is exactly the condition for a nonempty class of such surfaces. In fact the linear horizontal differential maps the higher layers to zero, so its homogeneous kernel contains them all. The Lie algebra of a homogeneous complement has no intersection with those layers and is graded, hence is a subspace of $V_1$. Being a Lie subalgebra contained in $V_1$, it is abelian. Conversely, if the restriction of the horizontal differential to $H$ is invertible, then the homomorphism onto $\R^c$ restricts to an isomorphism on $\exp H$, and any group element can be right-multiplied by the unique inverse of the corresponding complement element to land in the kernel. This yields the required splitting. In particular, every $c=1$ is admissible, and such defining functions exist, for example the horizontal coordinate projection onto $H$.

\begin{theorem}\label{threshold}
Fix $G$, an admissible positive codimension $c$, and integers $m,k\ge1$, with $0\le\alpha\le1$. The assertion that every intrinsically $(m,\alpha)$-regular surface of codimension $c$ is a Euclidean $C^k$ submanifold of dimension $N-c$ is equivalent to $m\ge ks$.
\end{theorem}

\begin{theorem}\label{blowup}
Every intrinsically $(s-1,1)$-regular surface of admissible codimension $c$ is locally a Euclidean Lipschitz graph. In coordinates centered at a surface point, split its lower-layer coordinate as $u=v+a$ with $a\in H$ a complementary horizontal subspace. Let $L$ be the linear map given by the lower-layer frame derivatives of a defining function $F$ at the point, and $B=L|_H$ invertible. Put $g(z)=-F(0,z)$. If the surface graph is $a=h(v,z)$, its Euclidean blow-ups satisfy
\begin{equation}\label{blowupidentity}
 t^{-1}h(tv,tz)=B^{-1}(t^{-1}g(tz)-Lv)+o(1)
\end{equation}
locally uniformly as $t\downarrow0$. Conversely, any Lipschitz $g$ with $g(0)=0$ is realized by such a graph, for any $L$ with $B$ invertible. If all the blow-up limits are planes, the family is precisely
\[
 \{Lu=Az:A\in\mathcal K\},
\]
for a nonempty compact connected set $\mathcal K\subset\operatorname{Hom}(V_s,\R^c)$. Conversely, every such $\mathcal K$ occurs for some surface with the specified $L$.
\end{theorem}

Theorem~\ref{threshold} concerns the Euclidean regularity of each embedded surface. Section~\ref{sec:upper} gives the derivative estimates; Section~\ref{sec:extension} constructs a linear trace extension and establishes its intrinsic regularity. The critical graph representation in Section~\ref{sec:graph} yields sharp examples in Section~\ref{sec:sharpness} and tangent families in Section~\ref{sec:tangents}.

\section{Euclidean derivatives from weighted derivatives}\label{sec:upper}
We record the exact trace regularity used below. Write
\[
 m=ls+r,\qquad 0\le r<s,\qquad
 \theta=(r+\alpha)/s.
\]
Let $Z=\{(0,z):z\in V_s\}$, a central linear subgroup of $G$.
\begin{proposition}\label{trace}
The restrictions to $Z$ of the local class $C_G^{m,\alpha}$ are exactly the following Euclidean local classes:
\begin{itemize}
 \item when $\theta=0$, $C^l$;
 \item when $\alpha>0$, $C^{l,\theta}$, including $\theta=1$;
 \item when $\alpha=0$ and $r>0$, $C^l$ with each order-$l$ derivative having locally uniform little-Hölder modulus $o(|h|^{r/s})$.
\end{itemize}
There is a linear right inverse to restriction, on the local class after cutoff outside a fixed smaller neighborhood. Furthermore the same Euclidean regularity conclusions hold in the full coordinate domain for every $C_G^{m,\alpha}$ function.
\end{proposition}

We begin with the upper regularity conclusions. For arbitrary left-invariant words of weight at most $m$, the intrinsic hypotheses also give their continuous derivatives, not only the ordered words occurring in the definition. To verify this, first mollify locally by convolution on the left with a smooth compactly supported approximate identity. A left-invariant derivative (differentiation along right multiplication by the corresponding exponential) commutes with this convolution. All prescribed derivatives of the mollified functions therefore converge locally uniformly to the given continuous derivatives, by the uniform continuity on compact neighborhoods.

For smooth functions, the interchange of adjacent fields uses $XY=YX+[X,Y]$; the commutator is a linear combination of adapted basis fields of the sum weight, and has one fewer factor. Sorting fields and inducting on the number of factors gives every word as a fixed linear combination of ordered words of the same weight. Consequently all such mollified word derivatives converge locally uniformly.

They give the usual successive derivatives of the unmollified function: induct on word length, integrate the next field derivative along its local flow on a compact interval and pass to the limit in the fundamental theorem of calculus. This also preserves the same-weight Hölder bound, since it concerns fixed finite linear combinations of the highest-order derivatives. Any word of weight less than $m$ has continuous further horizontal derivatives, so it is locally Lipschitz for the Carnot--Carathéodory distance (integrate along short horizontal curves confined to a compact neighborhood). That distance is comparable to $d_G$ by homogeneity and compactness of the unit sphere, or the finite-dimensional ball-box estimate.

Each ordinary coordinate partial derivative is a linear combination of all the frame fields with smooth coefficients, since those fields form an everywhere invertible frame. Products of at most $l$ coordinate derivatives are thus sums of such coefficients times words of weight at most $ls$; the product rule on coefficients never increases the total number of fields beyond $l$. The corresponding derivatives of mollified functions converge uniformly on compact sets, and integration along Euclidean coordinate segments proves they are the ordinary derivatives of the unmollified function. In particular, it is Euclidean $C^l$.

For a word $W$ of weight at most $ls$, its value $v=Wf$ has the intrinsic regularity needed for a Taylor remainder of weight $r$: words in $v$ of weight at most $r$ are words in $f$ of total weight at most $m$. At order $r$ the derivatives have the required $\alpha$-Hölder bound, either from the highest weight class or, if their total weight is less than $m$, from the horizontal Lipschitz bound just proved. If $r=0$ this is the corresponding continuity or Hölder statement for $v$ itself. Consider displacement from $p$ to $p\exp(tX)$ along an adapted basis field of weight $i$. When $i\le r$, the first derivative of $v$ along this flow exists and is bounded on compact sets, so the difference is $O(|t|)$. When $i>r$ the homogeneous Taylor polynomial of weight $r$ along the displacement reduces to its constant term: every nonconstant monomial on the axis $tX$ has weight at least $i$. The stratified Taylor inequality in \cite[Theorem 2.13 and its proof]{IM} gives
\[
 |v(p\exp(tX))-v(p)|\le C|t|^{(r+\alpha)/i}
\]
for $\alpha>0$, and gives $o(|t|^{r/i})$ uniformly on compact sets for $\alpha=0$, $r>0$. Indeed, the group distance of the axis increment is a fixed multiple of $|t|^{1/i}$; in the zero-exponent Hölder case the cited proof bounds the remainder by the radius to weight $r$ times the modulus of continuity of all weight-$r$ derivatives on a slightly enlarged radius ball. Continuity on a compact neighborhood makes this modulus tend uniformly to zero.

For $r=0$ and $\alpha>0$ use the definition directly, and for $r=\alpha=0$ just continuity.

For sufficiently close points $p,q$ in a compact coordinate patch, the group difference $p^{-1}q$ can be written as a product of adapted axis exponentials. The map from their parameters to the group element is smooth with derivative the identity at zero, hence has a smooth local inverse. Each parameter of this difference is $O(|p-q|)$ uniformly on the compact patch, by the smoothness of the group difference and its vanishing on the diagonal. Successively move between the points along these coordinate flows, staying in a compact neighborhood; the previous bounds apply to each increment. For $i>r$, we have $r+\alpha\le r+1\le i\le s$, so $\theta\le(r+\alpha)/i\le1$. For $i\le r$, the Lipschitz bound is also $O(|p-q|^\theta)$ since $\theta\le1$. Summing gives this estimate in the positive H\"older case. When $\alpha=0$, $r>0$, one has $r/s<1$; both the terms $O(|p-q|)$ and the little-Hölder terms along weights $i>r$ yield the uniform $o(|p-q|^{r/s})$, because the higher exponents can only improve the estimate. Multiplying by smooth coefficient functions on the compact patch maintains these bounds, by the product rule for differences and boundedness of the word values. This proves the upper regularity statement for the ordinary order-$l$ derivatives, and in particular its restriction to the central layer.

Taking $m\ge ks$, the ordinary $C^k$ conclusion applies to the defining vector map of a regular surface. Its horizontal Jacobian is surjective, so its Euclidean differential, which restricts to it along the horizontal fields, is also surjective. The ordinary implicit function theorem gives a Euclidean $C^k$ submanifold of dimension $N-c$. This proves the sufficient half of Theorem~\ref{threshold}; for $k=1$ this is the result already supplied in \cite[Section 5.4]{IM}.

\section{A linear extension of top-layer traces}\label{sec:extension}
We prove the converse of Proposition~\ref{trace} and make the extension explicit. Let
\[
 R(u)=\bigg(\sum_{i=1}^{s-1}|u_i|^{2M_s/i}\bigg)^{1/(2M_s)},
 \qquad M_s=(s-1)!.
\]
The exponents $2M_s/i$ are even integers, so $R$ is smooth away from $u=0$ and positive there. It is homogeneous of degree one under the lower-layer dilation, and comparable to the quotient homogeneous distance from the identity in $G/Z$ by compactness of a graded unit sphere. Since such a quotient distance is controlled by the ambient group distance, the radius $R$ changes by at most a constant times the group distance in the following sense: if $d_G(p,q)\ll R(u_p)$ then $R(u_q)\asymp R(u_p)$; if $R(u_p)\lesssim d_G(p,q)$ then also $R(u_q)\lesssim d_G(p,q)$. These assertions follow by the triangle inequalities in the quotient and the comparability with $R$, with a sufficiently small fixed ratio in the first assertion.

Choose a smooth compactly supported kernel $\phi$ of integral one on $V_s$, let $d_s=\dim V_s$, and put $\phi_j(v)=j^{-d_s}\phi(v/j)$. Define
\[
 \psi=\sum_{j=1}^{l+1}(-1)^{j-1}\binom{l+1}{j}\phi_j.
\]
Every moment of $\phi_j$ of multi-index magnitude $a$ is $j^a$ times the corresponding moment of $\phi$. The finite-difference identity
$\sum_{j=0}^{l+1}(-1)^j\binom{l+1}{j} j^a=0$ for $0\le a\le l$
follows by taking $l+1$ successive differences of a polynomial of degree at most $l$ (at $a=0$ interpret $j^0=1$). Thus $\int\psi=1$ and the moments of positive orders through $l$ vanish. For trace data $g$ in the stated Euclidean class, set
\begin{equation}\label{extension}
 (Eg)(u,z)=\int_{V_s}g(z-R(u)^s v)\psi(v)\,dv,\qquad (Eg)(0,z)=g(z).
\end{equation}
The formula is linear; if necessary multiply $g$ by a smooth cutoff equal to one near the region of interest to define it globally, which preserves each of the stated local classes. It reproduces every polynomial of ordinary degree at most $l$ in $z$ by expanding that polynomial inside the integral and using the moments. Away from $u=0$ it is smooth: express it as an integral in $y$ of $g(y)$ times $R(u)^{-s d_s}\psi((z-y)/R(u)^s)$, and perform all differentiations on the smooth kernel at positive scale.

\subsection{Weighted annular estimates}
Put $\sigma=m+\alpha$. For $a\in V_s$ denote by $P_a$ the ordinary degree-$l$ Taylor polynomial of $g$ about $a$. By the defining Hölder or little-Hölder assumption on its highest derivatives, Taylor's formula gives, locally uniformly in $a$, for $0\le b\le l$,
\begin{equation}\label{taylor}
 \sup_{|z-a|\le Ct^s}|D^b(g-P_a)(z)|\le C't^{\sigma-sb}.
\end{equation}
For $\alpha=0$ the right hand side can be replaced by $o(t^{m-sb})$ uniformly on compact sets. In fact the $l$-th derivative difference is $O(|z-a|^\theta)$ (or the corresponding little estimate) by hypothesis, and integration along segments yields the additional power $|z-a|^{l-b}$ for lower derivatives, with the Taylor polynomial canceling all the lower terms at $a$. At $\theta=0$ only continuity of the $l$-th derivatives is required and gives the uniform little estimate with exponent zero at the top derivative. These statements also cover $l=0$ by direct use of the trace modulus. In all cases $s(l-b+\theta)=\sigma-sb$.

For a word $W$ of weight $j$ in the left-invariant fields, we claim
\begin{equation}\label{annulus}
 |W(Eg-P_a)(u,z)|\le C_W t^{\sigma-j}
 \quad\text{if }R(u)\asymp t,\ |z-a|\le C t^s,
\end{equation}
with the analogous uniform little estimate when $\alpha=0$. To see this, first translate centrally by $a$, which affects only the $z$ coordinate. Then dilate by factor $1/t$; the lower-layer radius of the resulting point is in a fixed compact annulus and its highest coordinate is bounded. Formula \eqref{extension} intertwines these transformations with the data transformation
$g-P_a\mapsto (g-P_a)(a+t^s\cdot)$. On the fixed annulus its variable-scale smoothing kernel and all the finitely many derivatives in the word $W$ have uniformly bounded size and compact support in the integration coordinate, since the scale is bounded away from zero and its derivatives are bounded. The corresponding derivative is bounded by a constant times the maximum of the transformed data there, namely $O(t^\sigma)$ or $o(t^m)$ by \eqref{taylor} with $b=0$. Every left-invariant word of weight $j$ scales by $t^{-j}$ in the original variables, proving \eqref{annulus}; beyond order $l$ all differentiations act on the smooth kernel.

\subsection{Differentiation at the center}
For $j\le m$, assign at $(0,z)$ the value $(WP_z)(0,z)$ to $W Eg$. This gives the continuous extension from off $Z$. Indeed, take $a=z$ in \eqref{annulus} and let $R\to0$: when $\sigma>j$ the error tends to zero; the remaining case $\alpha=0,j=m$ uses the little estimate.

The polynomial derivatives $WP_z$ evaluated at $(u,z)$ tend to their values on the spine uniformly on compact sets, because their coefficients depend continuously on the Taylor derivatives of $g$ at $z$ and the frame coefficients are smooth. These spine values are also the actual successive derivatives. We prove this by induction on word length. Suppose the word $W$ of weight $j$ already has the assigned classical values. To differentiate it along a weight-$i$ adapted field $X$ with $j+i\le m$, start at $(0,z)$ and follow the flow $(0,z)\exp(hX)$. If $i<s$, this point is $(hX,z)$ in first-kind coordinates by centrality of $(0,z)$. Its low radius is comparable to $|h|^{1/i}$. Apply \eqref{annulus} to $W(Eg-P_z)$ at that point. The quotient of this error by $|h|$ tends to zero: the exponent $(\sigma-j)/i$ is at least one, with strict inequality unless $j+i=m,\alpha=0$, and in that case the little estimate applies. At the base point the error is zero by definition. Hence, the derivative equals $(XWP_z)(0,z)$.

If $i=s$ the flow remains on $Z$. For a polynomial $P_z$ centered at $(0,z)$ built solely from the highest-layer increment, each homogeneous monomial of ordinary degree $b$ in that increment has weight $sb$. Applying a word of weight $j$ and evaluating at the center can be nonzero only for $sb=j$: if $sb<j$ the derivative polynomial is zero, while if $sb>j$ its resulting positive weight forces its value at the dilation-fixed origin to vanish. Therefore the spine value $(WP_z)(0,z)$ is a fixed linear combination of Euclidean derivatives of $g$ of order $j/s$ when that is an integer, and zero otherwise. If $j+s\le m$, the next ordinary derivative is available, of order at most $l$, and the same weight computation (or central commutation of the field $X$ with all other fields) gives precisely $(XWP_z)(0,z)$. This proves the induction and all required continuous word derivatives.

\subsection{Highest-weight increments}
We establish the highest-weight H\"older bound for $\alpha>0$. Fix a word $W$ of weight $m$ (including the empty word when $m=0$), and nearby points $p=(u,z),q=(u',z')$ in a compact coordinate neighborhood. Put $d=d_G(p,q)>0$. First suppose $d\le c_0 R(u)$ with a sufficiently small constant $c_0>0$. By equivalence of $d_G$ and the Carnot--Carath\'eodory distance, a horizontal curve $\gamma$ of length at most $C d$ joins the points. Fix a slight compact enlargement $K'$ of the original compact patch inside the defining neighborhood. Every point of the curve has group distance at most $C'd$ from $p$, by the length bound and metric comparison, so for sufficiently small $d$ the entire curve lies in $K'$. Taking $c_0$ small enough and using the quotient-distance comparison gives $R(u_*)\asymp R(u)$ at each $(u_*,z_*)\in\gamma$. Every central polynomial $P_a$ has weight at most $ls\le m$, so any additional horizontal derivative of $WP_a$ is zero, independently of the choice of $a$. Apply \eqref{annulus} at weight $m+1$ with the Taylor center $a=z_*$ at each point. The centers lie in the compact top-layer projection of $K'$, and the bound is uniform there by the local uniform Taylor estimate \eqref{taylor} on a fixed larger top-layer neighborhood. Hence, the horizontal derivative of $WEg$ along the curve is bounded by $C R(u)^{\alpha-1}$. Integration yields
\[
 |WEg(p)-WEg(q)|\le Cd R(u)^{\alpha-1}\le C' d^\alpha,
\]
as $0<\alpha\le1$ and $d\le c_0 R(u)$.

In the other case $R(u),R(u')\le Cd$. Their top-layer difference satisfies $|z-z'|\le Cd^s$: use a central translation to remove $z$ from both points, and dilate by $1/d$. The low coordinates are now bounded; the first translated point has zero top coordinate and hence bounded group radius; the second is within unit group distance and therefore also has bounded coordinates by the homogeneous gauge comparison. Scaling back proves the estimate. Approximate each $WEg$ by $WP_z$ or $WP_{z'}$ using \eqref{annulus} at its own center; the errors are $O(d^\alpha)$ since the lower radius is at most $Cd$, and are zero on the spine. These polynomial derivatives are constants or zero, because the word has weight $m$ and each polynomial has weight at most $ls\le m$. A nonzero value can occur only when $m=ls$, in which case it is given by a fixed linear combination of order-$l$ derivatives of $g$ at the center. Their difference is $O(|z-z'|^{\alpha/s})$ by the trace assumption, which is $O(d^\alpha)$. This proves the required Hölder bound for the second case as well. The two cases give the intrinsic class $Eg\in C_G^{m,\alpha}$, including the endpoint $\alpha=1$ and the separately handled zero Hölder case. Since \eqref{extension} restricts exactly to $g$, Proposition~\ref{trace} follows.

\begin{corollary}\label{closed}
For every nonempty closed set $A\subset V_s$ there exists a nonnegative $U\in C_G^{s-1,1}$ whose zero set is $\{0\}\times A$, all of whose positive-weight derivatives of weight at most $s-1$ vanish on $Z$, and such that
\[
 U(u,z)\asymp d_G((u,z),\{0\}\times A)^s.
\]
\end{corollary}
\begin{proof}
Use the $l=0$ extension \eqref{extension} with a nonnegative kernel of integral one and $g(z)=\operatorname{dist}_{\rm E}(z,A)$; it is a globally Lipschitz function. Put $U=R(u)^s+Eg(u,z)$. The smooth function $R^s$ off $Z$ is homogeneous of weight $s$ and independent of $z$. Its word derivatives of weight $j$ there are $O(R^{s-j})$: dilation reduces the lower coordinates to the radius-one compact set, and the derivatives are also independent of $z$, by centrality. Extend the derivatives of weights $1$ through $s-1$ by zero at $Z$. The same difference-quotient induction as for \eqref{annulus} proves these are their actual continuous derivatives: along a weight-$i<s$ flow out of $Z$ the quotient error has exponent $(s-j)/i>1$ whenever $j+i\le s-1$, whereas highest-layer flows leave the assigned values zero. For a derivative of weight $s-1$ the nearby-path estimate used after \eqref{annulus} bounds its difference by $C d_G(p,q)$ when the distance is small compared with the lower radius, since its horizontal derivative off $Z$ has weight $s$ and hence is bounded. Otherwise both radii are $O(d_G(p,q))$ and the size bound gives the same conclusion. Thus $R^s\in C_G^{s-1,1}$ with vanishing spine derivatives; $Eg$ has the same properties concerning positive weights by Proposition~\ref{trace}. The integral is nonnegative, and $|Eg-g(z)|\le CR^s$. It follows that $R^s+Eg\asymp R^s+g(z)$: the upper estimate is direct, and for the lower use $g(z)\le Eg+CR^s$. Finally, central translation and homogeneity of the distance give
$ d_G((u,z),(0,a))\asymp R(u)+|z-a|^{1/s} $
for each $a\in A$. Taking the infimum and raising to the $s$-th power proves the comparison. Its nonnegativity and the closedness of $A$ imply exactly the indicated zero set.
\end{proof}

\section{Critical Euclidean Lipschitz graphs}\label{sec:graph}
Suppose $F\in[C_G^{s-1,1}]^c$ is a defining function in a neighborhood of a point on the surface. Move the point to the identity by left translation, a polynomial Euclidean diffeomorphism, and write $F(0,0)=0$. Proposition~\ref{trace} with $l=0,r=s-1,\alpha=1$ proves that $F$ is Euclidean locally Lipschitz. Define $L$ on the lower-layer coordinates to take each basis vector of weight at most $s-1$ to the corresponding frame derivative of $F$ at zero. We now show that for two points with the same highest coordinate,
\begin{equation}\label{lowerdiff}
 F(u',z)-F(u,z)=L(u'-u)+o(1)|u'-u|,
\end{equation}
where the small quantity tends to zero uniformly as both points approach the origin.

Indeed, express $(u,z)^{-1}(u',z)$ as a product of fixed ordered adapted-axis exponentials, with parameters $\tau_i((u,z),(u',z))$ smooth in the two arguments near the diagonal. The parameter map is zero when its two arguments coincide. Its derivative with respect to the second Euclidean coordinates at the origin is the identity, since the adapted basis vectors are identified with the coordinate directions there and the derivative of the ordered product map is the identity. By the mean value formula in the terminal coordinate, if both points have norm at most $\epsilon$, the parameters are $u_i'-u_i+O(\epsilon|u'-u|)$ in the lower layers and $O(\epsilon|u'-u|)$ in the highest layer.

In successively following these axis flows, intermediate points tend uniformly to zero as the endpoints do. For each lower-layer flow the respective derivative of $F$ is continuous because its weight is at most $s-1$. Integration along the flow thus gives the derivative at the origin times its parameter, plus $o(1)$ times the absolute value of the parameter. For each highest-layer flow we use the Euclidean Lipschitz bound for $F$: the Euclidean displacement of a highest-layer axis is its parameter (it is a central translation), so its contribution is $O(\epsilon|u'-u|)$. Adding all flows proves \eqref{lowerdiff}.

Choose a horizontal complement $H$ at the origin and split $u=v+a$ linearly with $a\in H$ and $v$ drawn from a complementary coordinate subspace of the lower layers. Then $B=L|_H$ is invertible. For each fixed parameter $(v,z)$ define
\[
 \mathcal C_{v,z}(a)=a-B^{-1}F(v+a,z).
\]
For $a,a'$ in a small ball around zero, equation \eqref{lowerdiff} bounds the norm of the difference of these maps by $\|B^{-1}\|o(1)|a-a'|$. Choose the neighborhood small enough for this ratio to be at most $1/2$, uniformly for all such parameters and $a$ values. Fix a sufficiently small closed $a$-ball of radius $r_0$ inside this neighborhood and reduce the open parameter ball so that $\|\mathcal C_{v,z}(0)\|\le r_0/2$, using $F(0,0)=0$ and continuity. The map takes the closed ball into itself and is a contraction, so has a unique fixed point $a=h(v,z)$. These are precisely the zeros in the product neighborhood.

For two sets of parameters, subtract the fixed point equations and apply the contraction in $a$ for one parameter, and the Euclidean Lipschitz bound of $F$ for the change of parameters holding the other fixed point constant. This gives
\[
 |h(v,z)-h(v',z')|\le\tfrac12|h(v,z)-h(v',z')|
                   +C|(v,z)-(v',z')|,
\]
which proves the Lipschitz graph assertion in Theorem~\ref{blowup}.

Now let $g(z)=-F(0,z)$. It is Lipschitz and $g(0)=0$. Take in \eqref{lowerdiff} the variable $u'=v+h(v,z)$ and $u=0$ at the same $z$. Since $F(u',z)=0$ and $F(0,z)=-g(z)$, we obtain
\[
 Bh(v,z)=g(z)-Lv+o(1)(|v|+|h(v,z)|).
\]
The Lipschitz graph through the origin gives $|h(tv,tz)|\le Ct(|v|+|z|)$ on bounded sets. Substitution and division by $t$, using the uniform smallness in \eqref{lowerdiff}, prove the local uniform identity \eqref{blowupidentity}.

\section{Sharpness at every integer order}\label{sec:sharpness}
We construct a counterexample already in the class $(ks-1,1)$, for every fixed $k\ge1$ and admissible $c$. Let $H\subset V_1$ be an abelian complement of dimension $c$, choose a linear projection $P:V_1\to H$ with range $H$, identify $H$ with $\R^c$, and choose $b\in H\setminus\{0\}$ and a nonzero covector $\ell\in V_s^*$ with $z_0\in V_s$, $\ell(z_0)=1$. Define the central function
\[
 g(z)=b\,\ell(z)^{k-1}|\ell(z)|.
\]
It belongs to ordinary $C^{k-1,1}$: in one variable it is $+t^k$ for $t\ge0$ and $-t^k$ for $t<0$, with the derivatives of orders below $k$ matching at zero and the last of those derivatives being piecewise linear and Lipschitz. Compose with the linear functional and multiply by $b$ to obtain the indicated multidimensional class. Use Proposition~\ref{trace} with $m=ks-1=(k-1)s+(s-1)$, $\alpha=1$, to form
\[
 F(u,z)=Pu_1-Eg(u,z),
\]
where the extension \eqref{extension} uses $l=k-1$. Then $F\in[C_G^{ks-1,1}]^c$. The lower-layer weight-one derivatives of $Eg$ at zero vanish by the central spine derivative computation, since $s>1$. Thus the horizontal differential of $F$ restricts to the identity on $H$ at zero, and by continuity it restricts to an invertible map on a full open neighborhood. It is surjective and has a homogeneous complement throughout by the complement argument in the Introduction. The zero set restricted to this neighborhood is consequently an intrinsically regular surface of the required codimension. As $ks-1\ge s-1$, it is also in the $(s-1,1)$ class: for any required smaller weight the derivatives have additional continuous horizontal derivatives and hence the local intrinsic Lipschitz property, while the case of equality uses the given highest-weight bound. The same observation shows that the defining function is in every lower integer class $(m,\alpha)$ with $1\le m\le ks-1$ and $0\le\alpha\le1$.

By Section~\ref{sec:graph} its local Euclidean graph can be written with $v$ in the kernel complement of $P$ in the lower layers and $a\in H$. In the graph consider $v=0$ and $z=tz_0$, and put $a(t)=h(0,tz_0)$. Since $a(t)$ has only weight one, $R(a(t))=|a(t)|$ with the fixed layer norm. Formula \eqref{extension}, the integral-one property of $\psi$, and local Lipschitz continuity of $g$ give
\[
 |Eg((a(t),0,\ldots,0),tz_0)-g(tz_0)|
 \le C|a(t)|^s\int |v|\,|\psi(v)|\,dv.
\]
For small $t$, the convolution arguments stay in a fixed compact neighborhood, so the Lipschitz bound is uniform. Since $\psi$ is smooth and compactly supported, its absolute first moment $\int |v|\,|\psi(v)|\,dv$ is finite. The defining equation $F=0$ gives
\[
 a(t)=b\,t^{k-1}|t|+O(|a(t)|^s).
\]
Since $a(t)$ is continuous and $a(0)=0$, and $s>1$, the error bound can first be absorbed into half of $|a(t)|$ for all sufficiently small $t$. This proves $|a(t)|\le C'|t|^k$. Substituting this estimate back into the error gives $O(|t|^{ks})=o(|t|^k)$. Dividing by $t^k$ yields distinct one-sided limits $b,-b$. Such a function cannot have a $k$-th order Taylor expansion at zero: if it were $C^k$, the bound $O(|t|^k)$ would force all Taylor coefficients of degrees below $k$ to vanish, and its order-$k$ coefficient would be the limit of $a(t)/t^k$ on both sides.

We now show that the zero set is not a Euclidean $C^k$ embedded submanifold near the origin. Suppose the graph near the origin were a Euclidean $C^k$ embedded submanifold of dimension $N-c$. Its tangent vectors arise as derivatives of $C^1$ curves in this graph. Every pair of points satisfies the Lipschitz slope inequality $|a-a'|\le C|(v,z)-(v',z')|$; dividing by the curve parameter and taking the limit yields this inequality for every tangent vector relative to its projection on $(v,z)$. The projection is therefore injective on the tangent space, and since both spaces have dimension $N-c$ it is an isomorphism there. The ordinary inverse function theorem applied to the projection in a $C^k$ submanifold chart gives a local $C^k$ graph over $(v,z)$, which must be the graph $h$ by uniqueness of its points above this base. Restricting to $(0,tz_0)$ would make $a(t)$ a $C^k$ function, the contradiction just obtained. This proves the necessary half of Theorem~\ref{threshold}, including the critical case $m=s-1,\alpha=1$ for Euclidean $C^1$.

\section{Realization of the planar Euclidean tangent families}\label{sec:tangents}
\subsection{Trace data and tangent limits}
Let $L$ and $H$ be as in Theorem~\ref{blowup}, with $B=L|_H$ invertible. Given any Euclidean Lipschitz $g:V_s\to\R^c$ near zero, $g(0)=0$, apply \eqref{extension} with $l=0,m=s-1,\alpha=1$. Then
\[
 F(u,z)=Lu-Eg(u,z)
\]
is an intrinsic $(s-1,1)$ defining function near zero. In fact the linear function of $u$ is smooth and has continuous field derivatives of all weights; $Eg$ has the required class by Proposition~\ref{trace}. Each of its field derivatives of lower-layer weight vanishes on $Z$, by the spine value calculation with $s$ not dividing those weights. Thus $F$ has precisely the specified lower-layer differential $L$ at the origin. Surjectivity on $H$ persists in a neighborhood by continuity, giving the complemented regular graph. Its highest-layer trace is $-g$, and \eqref{blowupidentity} holds. This proves the converse realization for arbitrary trace data.

For a fixed such graph, consider its limits under ordinary Euclidean dilations $x\mapsto x/t$, $t\downarrow0$. Because the graph is locally Lipschitz through zero, the rescaled graph functions form an equicontinuous and locally uniformly bounded family on domains exhausting the base space. By the Arzelà--Ascoli theorem and diagonal extraction every sequence of scales tending to zero has a locally uniformly convergent subsequence. Convergence of these functions is equivalent to local graph convergence in the following sense: local uniform convergence implies locally uniform convergence of their distance functions, by matching the base coordinates for nearby graph points and observing that bounded points of the graph have bounded bases. Conversely, any subsequential limit of distance functions must agree with the graph of a locally uniformly convergent subsubsequence of the functions, by this implication. The uniform Lipschitz bound means each limiting graph identifies its function, so the families of subsequential graph limits are precisely those given by the limiting functions.

By \eqref{blowupidentity}, all these limits correspond exactly to the locally uniform subsequential limits $\widetilde g$ of $t^{-1}g(t\cdot)$ via the graph $B^{-1}(\widetilde g(z)-Lv)$. If the resulting graph is a plane it passes through zero and is the graph of a linear map on its base (its projection is a bijective linear map because it is a graph on the whole space). Therefore $\widetilde g$ is linear on $V_s$. Conversely, a linear $\widetilde g(z)=Az$ gives the plane $Lu=Az$.

The family of all such limiting functions is compact, nonempty, and connected. To see connectedness explicitly, extend the Lipschitz $g$ near zero to a global Lipschitz function by first restricting to a smaller neighborhood and multiplying by a smooth cutoff vanishing outside the original one; the extension by zero is Lipschitz, since the cutoff vanishes on a neighborhood of the boundary, and does not affect the blow-up limits. For $t>0$ the map $t\mapsto g(t\cdot)/t$ is continuous in the locally uniform topology: on any fixed compact set, for $t$ bounded away from zero, the Lipschitz bound controls the variation of the numerator and the denominator is continuous. The family for $0<t\le t_0$ is uniformly Lipschitz and vanishes at zero. Arzelà--Ascoli on a countable compact exhaustion gives relatively compact closure in the topology of locally uniform convergence.

It is connected as the continuous image of an interval followed by closure. Intersecting the nested closures for $t_0=1/n$ gives a nonempty compact connected set, and this intersection is exactly the cluster set as $t\downarrow0$ by choosing a nearby element at each scale. If every limit is linear the locally uniform topology on the finite-dimensional space of linear maps is the matrix norm topology (evaluate on the unit sphere for one direction, use linearity for the converse). Thus the slope family is exactly a compact connected matrix set $\mathcal K$ as claimed.

\subsection{Realization by slow variation}
Let $\mathcal K$ be a nonempty compact connected set of slope matrices. In the finite-dimensional matrix space, for every $\epsilon>0$ a compact connected set is $\epsilon$-chain connected. Indeed, within $\mathcal K$ the class reachable from a point by finite steps shorter than $\epsilon$ is open in the relative topology, and its complement is also open, so connectedness makes this class the whole set.

Choose a sequence $\epsilon_n\downarrow0$ and a finite $\epsilon_n$-net of $\mathcal K$ for each $n$. Starting at a point of the set, at stage $n$ join the previous endpoint to every net point in succession by finite $\epsilon_n$-chains with vertices in $\mathcal K$. Interpolate adjacent vertices along the straight segment using a fixed smooth scalar interpolation on a unit time interval, equal to zero and one near the respective endpoints. The interpolating path is smooth across all junctions, has speed bounded by a constant times the step size, and remains within $\epsilon_n$ of $\mathcal K$ during that stage. Add a unit interval of rest at each stage to ensure the total time tends to infinity even when some chains contain no steps; extend the path for negative time by its initial constant value. We obtain a bounded smooth path $A(\tau)$ on the matrix space for which $A'(\tau)\to0$ and whose cluster set as $\tau\to+\infty$ is exactly $\mathcal K$. Indeed, the distance to the compact set tends to zero, all net points are visited at times tending to infinity, and the mesh tends to zero.

Define
\[
 g(z)=A(-\log|z|)z\quad(z\ne0),\qquad g(0)=0.
\]
This function is Lipschitz. Away from zero its ordinary derivative is bounded by $\sup_\tau(\|A(\tau)\|+\|A'(\tau)\|)$, by the product rule and $\|D\log|z|\|=1/|z|$. At zero continuity and the linear magnitude bound hold. Integrating the derivative along a segment avoiding zero gives the Lipschitz estimate; for a segment through zero integrate on either part and use the magnitude bound at zero.

For fixed $0<\epsilon<M$, uniformly in $\epsilon\le|z|\le M$, with $\tau=-\log t$ we have
\[
 t^{-1}g(tz)-A(\tau)z=\big(A(\tau-\log|z|)-A(\tau)\big)z\to0,
\]
because the time difference is uniformly bounded, and the path speed tends to zero uniformly on every such translated bounded interval near infinity. For $|z|<\epsilon$ the expression has magnitude at most $2\|A\|_\infty\epsilon$. Since $\epsilon$ can be made arbitrarily small, the convergence holds locally uniformly for all $z$. Therefore the cluster family of the rescaled trace functions consists precisely of the linear maps $z\mapsto Az$ for $A\in\mathcal K$. The construction of $F$ above and \eqref{blowupidentity} realize precisely those planes. At the origin the homogeneous tangent subgroup in \cite[Definition 3.2]{IM} is the unique subgroup $\ker d_HF(0)$, given by the horizontal part of $L$ and containing all higher layers, independently of the trace cluster family. This completes Theorem~\ref{blowup}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}